\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Poisson}{Poisson}

\DeclareMathOperator{\Multinomial}{Multinomial}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Bin}{Bin}

\newcommand{\E}{\mathbb E}
\newcommand{\Pbb}{\mathbb P}
\newcommand{\N}{\mathbb N}

\newcommand{\1}{\mathbf 1}

\title{Nonuniform Coverage and the\\Terminal-Cloud Staircase}
\author{Christopher D. Long}
\date{1 December 2026}
\hypersetup{pdftitle={Nonuniform Coverage and the Terminal-Cloud Staircase},pdfauthor={Christopher D. Long}}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For independent Poisson read counts with a common recovery threshold, we minimize the expected number of unrecovered types under a fixed total read intensity. At threshold one, full uniformity is uniquely optimal. At higher thresholds, every minimizer is uniform on its positive support. We solve the remaining discrete optimization: the optimal support grows through an exact nondecreasing staircase with unique adjacent crossings and no skipped support sizes. A two-point collapse argument gives the optimizer classification, while the elasticity of a Poisson tail orders the phase boundaries. The staircase extends to every real Gamma shape greater than one. For exactly \(m\) multinomial reads, we classify all expected-coverage optimizers, including unequal two-type ties at \(m=2t-1\). We also give concentration bounds and conservative guarantees under calibration uncertainty and random sampling environments. These bounds concern specified allocations; the expected-defect objective must be distinguished from the probability of recovering a prescribed number of types.
\end{abstract}

\section{Introduction}
When recovering a type requires multiple observations, spreading a small
read budget over every type can be inefficient. The expected number of
unrecovered types can instead be reduced by leaving some types inactive
and allocating equally among the rest. We prove this statement and
completely determine how the optimal support changes with the budget.

The central results are Theorems~\ref{thm:active-uniform-terminal-cloud}
and~\ref{thm:terminal-cloud-staircase}. The first reduces a continuous
simplex optimization to equal-positive-coordinate allocations. The
second gives a unique crossing between each adjacent pair of supports,
orders all these crossings, and localizes the optimum to the two
integers surrounding a single scale \(M/\rho_t\).

The coverage interpretation is motivated by DNA storage
\cite{BarLevSabaryGabrysYaakobi2025}. Nonuniform coupon collection,
caching, and self-organizing search share a classical probabilistic
framework \cite{FGT1992}; stochastic first-copy optimization is treated
in~\cite[arXiv v1, Theorems~2--3]{Anceaume2015}. Multiple-copy computations for arbitrary
sampling laws are developed in~\cite{Abraham2026}.

In the wider resource-allocation problem with S-shaped returns, A\u{g}ral\i{} and Geunes~\cite{AgraliGeunes2009} study algorithms and structural restrictions for general return functions. Here the specific Gamma and binomial densities permit a pairwise comparison and explicit equality cases. Dupraz et al.~\cite{Dupraz2026} optimize inner and outer code rates for mean read cost under specified sampling probabilities. Cao, Zhou and Chen~\cite{CaoZhouChen2026} study coverage reliability under empirical nonuniform channels. Cao and Kiah~\cite{CaoKiah2026} study mean random access to a specified information symbol. Group draws introduce a further distinction: Long~\cite[Theorem~4.2]{LongPackages2026} studies full collection with several types per draw, including common multiplicities in Poissonized time. Optimizing the expected probability mass of unseen types under an entropy constraint~\cite{LongMissing2026} weights each missing indicator by its own sampling probability. Here each unrecovered type contributes one.

Our companion paper~\cite{LongGamma2026} optimizes the probability of
recovering at least \(k\) types and extends that optimizer theorem to
all positive common Gamma shapes. For shapes greater than one and
\(k\ge2\), it also proves global crossing uniqueness and consecutive
MDS support phases. The two staircase theorems have independent proofs.
An expected-defect minimizer need not maximize MDS success: a support
smaller than \(k\) cannot recover \(k\) types at all. The two objectives
can therefore have different optimizing supports and phase boundaries.

Sections~\ref{sec:cloud-proofs} and~\ref{sec:cloud-examples} contain
the extremal proofs and examples. The remaining sections give a compact
coverage toolkit: exact independent-recovery probabilities,
concentration, fixed-read transfer, and calibration guarantees.
These probability identities and bounds are separated from the
optimizer classification.

\section{Model and principal results}
For an integer \(n\ge1\), write \([n]=\{1,\ldots,n\}\) and
\(\Delta_n=\{p\in[0,1]^n:\sum_i p_i=1\}\). Fix \(M>0\) and
an integer threshold \(t\ge1\). Independent Poisson counts
\(N_i\sim\Poisson(Mp_i)\) recover type \(i\) exactly when
\(N_i\ge t\). Put \(\lambda_i=Mp_i\), and define
\[
 \phi_t(x)=1-e^{-x}\sum_{j=0}^{t-1}\frac{x^j}{j!},\qquad
 \psi_t(x)=1-\phi_t(x),\qquad
 U_{M,t}=\sum_{i=1}^n\1_{\{N_i<t\}}.
\]
The expected terminal low-count cloud is
\[
 \Lambda_t(M;p)=\E U_{M,t}=\sum_i\psi_t(Mp_i).
\]
An allocation is \emph{active-uniform} when all its positive coordinates
are equal. At threshold one, strict convexity gives
\[
 \Lambda_1(M;p)=\sum_i e^{-Mp_i}\ge ne^{-M/n},
\]
with equality only at \(p_i=1/n\). For \(t\ge2\),
\[
 \psi_t''(x)=\frac{e^{-x}x^{t-2}}{(t-1)!}(x-(t-1)),
\]
so this Jensen argument cannot apply globally.
\begin{theorem}[Active-uniform minimizers for the expected terminal cloud]\label{thm:active-uniform-terminal-cloud}
Fix \(n\ge2\), \(M>0\), and \(t\ge2\).  For \(p\in\Delta_n\), define
\[
  \Lambda_t(M;p)=\sum_{i=1}^n \psi_t(Mp_i),
  \qquad
  \psi_t(\lambda)=e^{-\lambda}\sum_{r=0}^{t-1}\frac{\lambda^r}{r!}.
\]
For \(q=1,\ldots,n\), set
\[
  \mathcal L_q(M)=(n-q)+q\psi_t(M/q).
\]
Then
\[
  \boxed{\min_{p\in\Delta_n}\Lambda_t(M;p)=\min_{1\le q\le n}\mathcal L_q(M).}
\]
Moreover, every global minimizer is, up to permutation, uniform on its positive support.  More precisely, if \(p^*\) minimizes \(\Lambda_t(M;\cdot)\), then there exists \(q\in\{1,\ldots,n\}\) such that exactly \(q\) coordinates of \(p^*\) are equal to \(1/q\), and all remaining coordinates are zero.  Conversely, if \(q\) minimizes \(\mathcal L_q(M)\), then every vector with exactly \(q\) entries equal to \(1/q\) and the remaining entries equal to zero is a global minimizer.
\end{theorem}

\begin{theorem}[Exact support staircase for the expected terminal cloud]
\label{thm:terminal-cloud-staircase}
Fix \(n\ge2\), \(M>0\), and \(t\ge1\).  Let
\[
  \mathcal L_q(M)=(n-q)+q\psi_t(M/q),
  \qquad 1\le q\le n.
\]
Equivalently, minimizing \(\mathcal L_q(M)\) is the same as maximizing
\[
  A_q(M)=q\phi_t(M/q).
\]
If \(t=1\), then \(q=n\) is the unique minimizer of \(\mathcal L_q(M)\) for every \(M>0\).

Assume now that \(t\ge2\).  There is a unique number \(\rho_t>0\) satisfying
\[
  \phi_t(\rho_t)=\rho_t\phi_t'(\rho_t).
\]
Equivalently,
\[
  e^{\rho_t}
  =
  \sum_{r=0}^{t-1}\frac{\rho_t^r}{r!}
  +\frac{\rho_t^t}{(t-1)!}.
\]
For each \(q=1,\ldots,n-1\), there is a unique phase boundary
\[
  \beta_q\in(q\rho_t,(q+1)\rho_t)
\]
defined by
\[
  q\phi_t(\beta_q/q)
  =(q+1)\phi_t(\beta_q/(q+1)).
\]
Set \(\beta_0=0\) and \(\beta_n=+\infty\).  Then
\[
  \beta_0<\beta_1<\cdots<\beta_{n-1}<\beta_n,
\]
and
\[
  \arg\min_{1\le r\le n}\mathcal L_r(M)
  =
  \{q:\beta_{q-1}\le M\le\beta_q\}.
\]
Equivalently, away from the phase boundaries,
\[
  q^*(M)=q
  \quad\Longleftrightarrow\quad
  \beta_{q-1}<M<\beta_q.
\]
At \(M=\beta_q\), the only tie is between support sizes \(q\) and \(q+1\).  Thus the optimal active support size is a nondecreasing staircase in \(M\), and it changes by one coordinate at a time.
\end{theorem}
The case \(n=1\) is immediate. For \(n\ge2\), the following proofs
establish both the complete optimizer classification and the global
phase diagram without invoking any MDS success theorem.

\section{Proofs of the allocation and staircase theorems}
\label{sec:cloud-proofs}
\subsection{Pairwise collapse}
\begin{theorem}[Abstract two-point collapse principle]
\label{thm:abstract-two-point-collapse}
Let $f:[0,\infty)\to\mathbb R$ be continuous.  Suppose that for every $S>0$, the function
\[
  h_S(a)=f(a)+f(S-a),\qquad 0\le a\le S,
\]
attains its minimum only among the three points
\[
  0,\qquad S/2,\qquad S.
\]
Then, for every $n\ge1$ and $M>0$,
\[
  \min_{\lambda_i\ge0,\ \sum_i\lambda_i=M}\sum_{i=1}^n f(\lambda_i)
  =\min_{1\le q\le n}\left\{(n-q)f(0)+qf(M/q)\right\}.
\]
Moreover, every global minimizer is active-uniform: up to permutation,
\[
  \lambda_1=\cdots=\lambda_q=M/q,
  \qquad
  \lambda_{q+1}=\cdots=\lambda_n=0
\]
for some $q\in\{1,\ldots,n\}$.
\end{theorem}

\begin{proof}
The allocation simplex is compact and the objective is continuous, so
a global minimizer exists.  Let $\lambda^*$ be one.  If two positive
coordinates of $\lambda^*$ are unequal, say $\lambda_i^*,\lambda_j^*>0$ and $\lambda_i^*\ne\lambda_j^*$, set $S=\lambda_i^*+\lambda_j^*$.  Holding all other coordinates fixed, the contribution of this pair is $h_S(\lambda_i^*)$.  Since $\lambda_i^*$ is neither $0$, nor $S/2$, nor $S$, the two-point hypothesis gives a replacement of the pair by one of $(0,S)$, $(S/2,S/2)$, or $(S,0)$ that strictly decreases the objective while preserving the total sum.  This contradicts minimality.  Hence all positive coordinates of $\lambda^*$ are equal.  If there are $q$ positive coordinates, their common value is $M/q$, and the objective value is $(n-q)f(0)+qf(M/q)$.  Taking the best $q$ gives the formula and the characterization of minimizers.
\end{proof}

\begin{lemma}[Two-point radial collapse]\label{lem:two-point-radial-collapse}
Fix \(t\ge2\) and \(S>0\).  Define
\[
  h_S(a)=\psi_t(a)+\psi_t(S-a),\qquad 0\le a\le S.
\]
Then every minimum of \(h_S\) on \([0,S]\) occurs at one of
\[
  a=0,\qquad a=S/2,\qquad a=S.
\]
Equivalently, if \(0<a<S\) and \(a\ne S/2\), then there is a point
\[
  b\in\{0,S/2,S\}
\]
such that
\[
  h_S(b)<h_S(a).
\]
\end{lemma}

\begin{proof}
We have
\[
  \psi_t'(\lambda)=-e^{-\lambda}\frac{\lambda^{t-1}}{(t-1)!}.
\]
Set
\[
  g(\lambda)=e^{-\lambda}\frac{\lambda^{t-1}}{(t-1)!},\qquad \lambda>0.
\]
The normalizing factor cancels in the logarithmic ratio below.  On \((0,S)\),
\[
  h_S'(a)=-g(a)+g(S-a).
\]
By the symmetry \(h_S(a)=h_S(S-a)\), it is enough to study \(0<a\le S/2\).  Put
\[
  G(a)=\log\frac{g(a)}{g(S-a)}
  =(t-1)\log\frac{a}{S-a}+S-2a.
\]
Then
\[
  G'(a)=(t-1)\left(\frac1a+\frac1{S-a}\right)-2
        =(t-1)\frac{S}{a(S-a)}-2,
\]
and
\[
  G''(a)=-(t-1)\frac{S(S-2a)}{a^2(S-a)^2}<0
  \qquad(0<a<S/2).
\]
Thus \(G\) is strictly concave on \((0,S/2)\).  Moreover,
\[
  \lim_{a\downarrow0}G(a)=-\infty,
  \qquad
  G(S/2)=0.
\]
The critical points of \(h_S\) in \((0,S/2]\) are exactly the zeros of \(G\).  Since \(G\) is strictly concave and the superlevel set \(\{a:G(a)\ge0\}\) is an interval containing \(S/2\), either \(G(a)<0\) for all \(0<a<S/2\), or there is a unique \(a_0\in(0,S/2)\) such that
\[
  G(a)<0\quad(0<a<a_0),
  \qquad
  G(a)>0\quad(a_0<a<S/2).
\]
In the first case, \(g(a)<g(S-a)\), so \(h_S'(a)>0\) on \((0,S/2)\); hence the minimum on \([0,S/2]\) occurs at \(0\).  In the second case, \(h_S'(a)>0\) on \((0,a_0)\) and \(h_S'(a)<0\) on \((a_0,S/2)\); hence \(h_S\) first increases and then decreases, and the minimum on \([0,S/2]\) occurs at one of the endpoints \(0\) or \(S/2\).  By symmetry, the minimum on the whole interval \([0,S]\) occurs at one of \(0,S/2,S\).

If \(0<a<S\) and \(a\ne S/2\), then \(a\) is not one of the three possible minimizers.  Therefore its value is strictly larger than the minimum over the three-point set \(\{0,S/2,S\}\), proving the final assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:active-uniform-terminal-cloud}]
Apply Theorem~\ref{thm:abstract-two-point-collapse} to \(f=\psi_t\),
using Lemma~\ref{lem:two-point-radial-collapse}. Since \(\psi_t(0)=1\),
the active-uniform value with support \(q\) is
\((n-q)+q\psi_t(M/q)\). The change of variables
\(\lambda_i=Mp_i\) is a bijection between \(\Delta_n\) and the
allocation simplex. This proves the minimum formula and both directions
of the equality classification.
\end{proof}

\subsection{Ordering the support crossings}
\begin{proof}[Proof of Theorem~\ref{thm:terminal-cloud-staircase}]
Since
\[
  \mathcal L_q(M)=(n-q)+q\psi_t(M/q)=n-q\phi_t(M/q),
\]
minimizing \(\mathcal L_q(M)\) over \(q\) is equivalent to maximizing
\[
  A_q(M)=q\phi_t(M/q).
\]
For \(x>0\), define
\[
  a_t(x)=\frac{\phi_t(x)}{x}.
\]
Then
\[
  A_q(M)=M a_t(M/q).
\]

For \(t=1\),
\[
  a_1(x)=\frac{1-e^{-x}}{x},
  \qquad
  a_1'(x)=\frac{(x+1)e^{-x}-1}{x^2}<0,
\]
where the strict inequality is equivalent to \(e^x>1+x\).  Thus
\(a_1\) is strictly decreasing on \((0,\infty)\).  Since \(M/q\) is
strictly decreasing as \(q\) increases, \(A_q(M)=M a_1(M/q)\) is strictly increasing in \(q\).  Hence \(q=n\) is the unique maximizer of \(A_q(M)\), equivalently the unique minimizer of \(\mathcal L_q(M)\).

Now assume \(t\ge2\).  We first prove that \(a_t\) has a single peak.  Since
\[
  \phi_t'(x)=e^{-x}\frac{x^{t-1}}{(t-1)!},
\]
set
\[
  s_t(x)=\frac{x\phi_t'(x)}{\phi_t(x)}.
\]
Using
\[
  \phi_t(x)=e^{-x}\sum_{r=t}^{\infty}\frac{x^r}{r!},
\]
we get
\[
  s_t(x)
  =\frac{x^t/(t-1)!}{\sum_{r=t}^{\infty}x^r/r!}
  =\frac{1}{(t-1)!\sum_{\ell=0}^{\infty}x^\ell/(t+\ell)!}.
\]
The denominator is strictly increasing in \(x\), so \(s_t\) is strictly decreasing on \((0,\infty)\).  Moreover,
\[
  \lim_{x\downarrow0}s_t(x)=t>1,
  \qquad
  \lim_{x\to\infty}s_t(x)=0.
\]
Hence there is a unique \(\rho_t>0\) such that \(s_t(\rho_t)=1\), which is exactly
\[
  \rho_t\phi_t'(\rho_t)=\phi_t(\rho_t).
\]
Multiplying this identity by \(e^{\rho_t}\) gives the displayed equivalent equation.

Furthermore,
\[
  \frac{d}{d\log x}\log a_t(x)
  =
  x\frac{d}{dx}\log\frac{\phi_t(x)}{x}
  =s_t(x)-1.
\]
Therefore \(a_t\) is strictly increasing on \((0,\rho_t)\) and strictly decreasing on \((\rho_t,\infty)\).

We next prove that adjacent support sizes cross exactly once.  Fix \(0<c<1\), and define
\[
  D_c(x)=\log a_t(x)-\log a_t(cx).
\]
Then
\[
  D_c'(x)
  =\frac{s_t(x)-1}{x}-c\frac{s_t(cx)-1}{cx}
  =\frac{s_t(x)-s_t(cx)}{x}<0,
\]
because \(s_t\) is strictly decreasing and \(cx<x\).  Thus \(D_c\) is strictly decreasing.  Since \(a_t\) is maximized at \(\rho_t\),
\[
  D_c(\rho_t)>0,
  \qquad
  D_c(\rho_t/c)<0.
\]
Therefore \(D_c\) has a unique zero \(\xi(c)\in(\rho_t,\rho_t/c)\).

For adjacent support sizes \(q\) and \(q+1\), take \(c=q/(q+1)\).  The equality
\[
  A_q(M)=A_{q+1}(M)
\]
is equivalent to
\[
  a_t(M/q)=a_t(M/(q+1)).
\]
Writing \(x=M/q\), this becomes \(a_t(x)=a_t(cx)\).  Hence the unique crossing is
\[
  \beta_q=q\xi\!\left(\frac{q}{q+1}\right).
\]
Since \(\xi(q/(q+1))\in(\rho_t,(q+1)\rho_t/q)\), we have
\[
  \beta_q\in(q\rho_t,(q+1)\rho_t).
\]
In particular,
\[
  \beta_q<(q+1)\rho_t<\beta_{q+1},
\]
so the phase boundaries are strictly ordered.

Finally, the sign of the adjacent difference is
\[
  A_q(M)>A_{q+1}(M)
  \quad\Longleftrightarrow\quad
  M<\beta_q,
\]
and
\[
  A_q(M)<A_{q+1}(M)
  \quad\Longleftrightarrow\quad
  M>\beta_q.
\]
If \(\beta_{q-1}<M<\beta_q\), then
\[
  A_1(M)<\cdots<A_q(M)>A_{q+1}(M)>\cdots>A_n(M),
\]
so \(q\) is the unique maximizer of \(A_r(M)\), equivalently the unique minimizer of \(\mathcal L_r(M)\).  If \(M=\beta_q\), the same adjacent-sign argument gives the single tie
\[
  A_q(M)=A_{q+1}(M),
\]
with strict inequalities on both sides.  This proves the staircase description.
\end{proof}
\begin{corollary}[Common real Gamma requirements]\label{cor:real-cloud}
Let \(F_\tau\) be the unit-rate Gamma distribution function of shape
\(\tau>0\). Under \(\sum_i\lambda_i=M>0\), minimize
\(\sum_i(1-F_\tau(\lambda_i))\). For \(0<\tau\le1\) the unique
minimizer is full uniformity. For \(\tau>1\) every minimizer is
active-uniform and the staircase and boundary ties of
Theorem~\ref{thm:terminal-cloud-staircase} hold with \(F_\tau\) in
place of \(\phi_t\) and \(\rho_\tau F_\tau'(\rho_\tau)=F_\tau(\rho_\tau)\).
\end{corollary}
\begin{proof}
For \(\tau\le1\) the Gamma density \(g_\tau\) is strictly decreasing,
so \(1-F_\tau\) is strictly convex on the closed half-line.
For \(\tau>1\), the logarithm of the density ratio at \(a,S-a\) is
\((\tau-1)\log(a/(S-a))+S-2a\). The proof of
Lemma~\ref{lem:two-point-radial-collapse} applies verbatim.
For the support comparison, substitution in the Gamma integral yields
\[
 \frac{F_\tau(x)}{xg_\tau(x)}
 =\int_0^1 v^{\tau-1}e^{x(1-v)}\,dv .
\]
This ratio increases strictly from \(1/\tau\) to infinity. Its
reciprocal is exactly the elasticity used to order the crossings.
The rest of the staircase proof uses only this strict decrease from
\(\tau>1\) to zero. For noninteger shapes the model is a continuous
completion requirement.
\end{proof}

\section{Consequences and examples}\label{sec:cloud-examples}
\begin{corollary}[Full-support threshold for the expected terminal cloud]\label{cor:cloud-full-support}
For \(t=1\), the globally uniform distribution \(p_i=1/n\) is the unique minimizer of \(\Lambda_t(M;p)\) for every \(M>0\).  For \(t\ge2\), with \(\beta_{n-1}\) as in Theorem \ref{thm:terminal-cloud-staircase}, the globally uniform distribution minimizes \(\Lambda_t(M;p)\) if and only if
\[
  M\ge \beta_{n-1}.
\]
It is the unique minimizer for \(M>\beta_{n-1}\), while at \(M=\beta_{n-1}\) it ties only with active-uniform laws of support size \(n-1\).
\end{corollary}

\begin{corollary}[Localization of the optimal support]\label{cor:cloud-localization}
For \(t\ge2\), define the clipping map
\[
  \kappa(r)=\min\{n,\max\{1,r\}\}.
\]
Every optimal support size \(q\in\arg\min_{1\le r\le n}\mathcal L_r(M)\) satisfies
\[
  q\in
  \left\{
  \kappa\!\left(\left\lfloor\frac{M}{\rho_t}\right\rfloor\right),
  \kappa\!\left(\left\lceil\frac{M}{\rho_t}\right\rceil\right)
  \right\}.
\]
Thus the exact support search is localized to the nearest integer support sizes around \(M/\rho_t\), with only endpoint clipping by \(1\) and \(n\).
\end{corollary}
\begin{proof}
If \(q\) is optimal, Theorem~\ref{thm:terminal-cloud-staircase} gives
\(\beta_{q-1}\le M\le\beta_q\).  For \(1<q<n\), the strict bounds
on the phase boundaries imply
\[
 (q-1)\rho_t<\beta_{q-1}\le M\le\beta_q<(q+1)\rho_t.
\]
Hence \(q-1<M/\rho_t<q+1\), so \(q\) is one of the floor or ceiling
of \(M/\rho_t\).  When \(q=1\) or \(q=n\), the same conclusion follows
after applying the clipping map to the one available finite boundary.
\end{proof}

\begin{example}[Low read depth and deliberate sacrifice]
Take \(n=2\), \(t=2\), and \(M=1\).  The two candidate active support sizes are
\[
  \mathcal L_1(1)=1+\psi_2(1)=1+2e^{-1}\approx1.7358,
\]
and
\[
  \mathcal L_2(1)=2\psi_2(1/2)=3e^{-1/2}\approx1.8196.
\]
Thus \(q^*=1\).  The expected two-read terminal cloud is minimized by sampling only one strand and leaving the other unprotected.  This illustrates why the higher-threshold objective is qualitatively different from the \(t=1\) case.
\end{example}

\begin{example}[Growth of the active support with read depth]
Let \(n=10\) and \(t=2\).  The critical intensity \(\rho_2\) is the unique solution of
\[
  e^{\rho_2}=1+\rho_2+\rho_2^2,
\]
so
\[
  \rho_2\approx1.79328.
\]
The exact staircase theorem therefore predicts that the optimal support grows approximately like \(M/\rho_2\), clipped at \(n\).  Direct evaluation of
\[
  \mathcal L_q(M)=10-q+q\psi_2(M/q)
\]
gives the following representative minimizers:
\[
\begin{array}{c|c|c|c}
M & q^* & \mathcal L_{q^*}(M) & \mathcal L_{10}(M)\\
\hline
5  & 3  & 8.5110 & 9.0980\\
10 & 6  & 7.0220 & 7.3576\\
20 & 10 & 4.0601 & 4.0601
\end{array}
\]
At low read depth, the expected terminal cloud is minimized by protecting only a small active subset.  As read depth increases, the optimal active support expands through adjacent support sizes, and eventually the full uniform distribution becomes optimal for this objective.
\end{example}

\begin{remark}[Water-filling interpretation]
Theorem \ref{thm:active-uniform-terminal-cloud} gives a precise sacrifice principle for the expected low-count cloud when \(t\ge2\).  At low read depth it may be better, for this objective, to protect only an active subset of strands and leave the rest unprotected.  This resembles classical water-filling in that an allocation problem collapses to an active set and an equalization rule on that active set, but the direction is reversed: here inactive coordinates are deliberately sacrificed because the hard threshold makes small intensities inefficient.  Theorem \ref{thm:terminal-cloud-staircase} completes this picture: the active support size is selected by an exact staircase with adjacent phase transitions, and the support is concentrated near \(M/\rho_t\).
\end{remark}

\section{Coverage probabilities and concentration}
\label{sec:coverage-toolkit}
In this toolkit, \(n\ge1\) and \(1\le k\le n\) are integers,
\(p\in\Delta_n\) is fixed, and \(M\ge0\) is a finite budget.
These statements evaluate or bound a specified allocation rather than
classify an optimum. Read counts take values in
\(\N=\{0,1,2,\ldots\}\). If a total \(N\sim\Poisson(M)\) of
independent reads is assigned with probabilities \(p\), the joint
probability generating function is
\[
 \E\prod_i z_i^{N_i}
 =\exp\!\left(M\left(\sum_i p_i z_i-1\right)\right)
 =\prod_i\exp(Mp_i(z_i-1)).
\]
Thus Poisson splitting gives independent counts of means \(Mp_i\).
At \(M=0\), all counts vanish. For hard thresholds,
\(\Lambda_t(0;p)=n\) for every \(p\); the preceding optimizer and
uniqueness theorems retain their positive-budget hypotheses.

\begin{proposition}[Independent recovery and the Poisson-binomial tail]
\label{thm:poissonized-identity}
For recovery curves \(s_i:\N\to[0,1]\), assume explicitly that,
conditional on the \emph{full} count vector, the reconstruction decisions
are independent and type \(i\) succeeds with probability \(s_i(N_i)\).
Then the recovery indicators are independent Bernoulli variables with
parameters
\[
 \theta_i(M)=\E s_i(N_i)
 =\sum_{r=0}^{\infty}s_i(r)e^{-Mp_i}\frac{(Mp_i)^r}{r!}.
\]
Recovery of at least \(k\) types has probability
\[
 P_{\rm succ}(M)=\Pbb\!\left(\sum_i B_i\ge k\right)
 =\sum_{j=k}^n[u^j]\prod_i(1-\theta_i(M)+\theta_i(M)u).
\]
At \(M=0\), \(\theta_i(0)=s_i(0)\), with the usual convention
\(0^0=1\) in the series. In particular, for
\(s_i(r)=\1_{\{r\ge t\}}\), one has \(\theta_i(M)=\phi_t(Mp_i)\).
\end{proposition}
\begin{proof}
For any recovery pattern, its conditional probability factors into
functions of the individual counts. Taking expectations over the
independent counts preserves this factorization and gives Bernoulli
parameters \(\theta_i\). Multiplication of their generating functions
gives the coefficient formula.
\end{proof}

\begin{proposition}[Exact dynamic program]\label{thm:dp}
Let \(d_i(j)=\Pbb(\sum_{h=1}^iB_h=j)\), \(0\le j<k\).
With \(d_0(0)=1\), all other initial entries zero, and \(d_i(-1)=0\),
\[
 d_i(j)=(1-\theta_i)d_{i-1}(j)+\theta_i d_{i-1}(j-1),\qquad
 P_{\rm succ}=1-\sum_{j=0}^{k-1}d_n(j).
\]
Given the recovery probabilities \(\theta_i\), this uses \(O(nk)\)
arithmetic operations and \(O(k)\) memory. For arbitrary curves
\(s_i:\N\to[0,1]\), \(P_{\rm succ}(M)\) is continuous on
\([0,\infty)\). If every \(s_i\) is nondecreasing, it is also
nondecreasing in \(M\); bisection then applies once a feasible target
bracket has been established.
\end{proposition}
\begin{proof}
Condition on \(B_i\) to obtain the recurrence, and retain only the
previous row. On \(0\le M\le A<\infty\), the absolute value of
the \(r\)-th series term for \(\theta_i(M)\) is at most
\(A^r/r!\). The series therefore converges uniformly on every compact
budget interval, without a monotonicity assumption on \(s_i\).
The tail is a polynomial in the \(\theta_i\), so it is continuous.
When the curves are nondecreasing, a Poisson-increment coupling and
the same independent uniforms for the decisions show monotonicity.
\end{proof}

\begin{proposition}[Terminal cloud and concentration]\label{thm:terminal-cloud}
Under the common hard threshold, \(U_{M,t}\) is Poisson-binomial with
\[
 \Lambda=\E U_{M,t}=\sum_i\psi_t(Mp_i),\qquad
 V=\Var(U_{M,t})=\sum_i\psi_t(Mp_i)(1-\psi_t(Mp_i)).
\]
An \([n,k]\) MDS code succeeds exactly when \(U_{M,t}\le n-k\).
Thus the first failing defect count is
\[
 r_{\rm fail}=n-k+1.
\]
For every \(s>0\),
\[
 \Pbb(U_{M,t}\ge\Lambda+s),\quad
 \Pbb(U_{M,t}\le\Lambda-s)
 \ \le\ \exp\!\left(-\frac{s^2}{2V+2s/3}\right).
\]
If \(\Lambda<r_{\rm fail}\), then
\[
 \Pbb(\mathrm{failure})
 \le \exp\!\left(-\frac{(r_{\rm fail}-\Lambda)^2}
                         {2V+2(r_{\rm fail}-\Lambda)/3}\right).
\]
For general independent recovery indicators, let
\(\mu=\sum_i\theta_i\) and \(v=\sum_i\theta_i(1-\theta_i)\).
If \(\mu>k-1\), then
\[
 \Pbb\!\left(\sum_i B_i<k\right)
 \le\exp\!\left(-\frac{(\mu-k+1)^2}{2v+2(\mu-k+1)/3}\right).
\]
In particular, for \(0<\delta<1\), success probability is at least
\(1-\delta\) whenever
\[
 \mu-k+1\ge\sqrt{2v\log(1/\delta)}+\frac23\log(1/\delta).
\]
For the hard-threshold model, \(\mu=n-\Lambda\) and \(v=V\), so the
two lattice gaps agree:
\[
 \mu-k+1=r_{\rm fail}-\Lambda.
\]
\end{proposition}
\begin{proof}
The defect indicators are independent Bernoulli variables with
parameters \(\psi_t(Mp_i)\), giving the moment formulas and recovery
event.  Since failure is exactly \(U_{M,t}\ge r_{\rm fail}\), apply
Bernstein's upper-tail inequality with
\(s=r_{\rm fail}-\Lambda>0\).  For general recovery indicators,
\(\sum_i B_i<k\) means \(\sum_iB_i\le k-1\), so Bernstein's lower-tail
inequality applies with displacement \(a=\mu-k+1>0\).  If
\(L=\log(1/\delta)\) and \(a\ge\sqrt{2vL}+2L/3\), direct expansion
gives \(a^2\ge L(2v+2a/3)\), proving the sufficient margin condition
\cite[Chapter~2]{BoucheronLugosiMassart2013}.
\end{proof}

\begin{remark}[Expected cloud is not success probability]
Minimizing \(\Lambda\) need not maximize \(\Pbb(U_{M,t}\le n-k)\).
For \(n=2,t=2,M=1\), the expected-cloud optimum has support one,
whereas recovery of both types requires positive allocation to both.
The companion paper~\cite{LongGamma2026} optimizes the binomial tail
for common Gamma shapes and proves its support-phase diagram
independently. Those phase boundaries belong to the success-probability
objective and need not coincide with the expected-cloud boundaries.
Concentration bounds above can be useful for a chosen law, but do not
identify an exact success-probability optimizer.
\end{remark}

\section{Fixed-read transfer}
\label{sec:fixed-read}
With exactly \(m\in\N\) reads, the counts are
\(C^{(m)}\sim\Multinomial(m;p)\). For an increasing count event
\(A\subseteq\N^n\), put
\(P_m(A)=\Pbb(C^{(m)}\in A)\) and
\(\Pi_\lambda(A)=\Pbb(Z^{(\lambda)}\in A)\), where
\(Z_i^{(\lambda)}\sim\Poisson(\lambda p_i)\) independently.

\begin{theorem}[De-Poissonization sandwich]\label{thm:depoissonization}
For every integer \(m\ge0\) and \(0<\varepsilon<1\),
\begin{align*}
 P_m(A)&\ge\Pi_{(1-\varepsilon)m}(A)
        -e^{-m[-\log(1-\varepsilon)-\varepsilon]},\\
 P_m(A)&\le\Pi_{(1+\varepsilon)m}(A)
        +e^{-m[\varepsilon-\log(1+\varepsilon)]}.
\end{align*}
\end{theorem}
\begin{proof}
If \(m=0\), then \(C^{(0)}=Z^{(0)}=0\) almost surely and both
exponential error terms equal one, so the inequalities hold directly.
Assume now \(m\ge1\). Construct all \(C^{(j)}\) from successive
prefixes of one infinite
sequence of independent reads. For an independent
\(T_\lambda\sim\Poisson(\lambda)\), the vector
\(C^{(T_\lambda)}\) has the law of \(Z^{(\lambda)}\).
Monotonicity of \(A\) gives
\[
 \Pi_{(1-\varepsilon)m}(A)\le P_m(A)+\Pbb(T_{(1-\varepsilon)m}>m),
\]
\[
 P_m(A)\le\Pi_{(1+\varepsilon)m}(A)+\Pbb(T_{(1+\varepsilon)m}<m).
\]
The Poisson exponential moment
\(\E e^{uT_\lambda}=e^{\lambda(e^u-1)}\), with
\(u=\log(m/\lambda)\), bounds the corresponding upper or lower tail
by \(\exp[-m\log(m/\lambda)+m-\lambda]\).
Substitution of the two means proves the inequalities.
\end{proof}

\begin{corollary}[Monotone recovery rules]\label{cor:monotone-transfer}
The sandwich applies to the hard-threshold MDS event
\(\{c:\#\{i:c_i\ge t\}\ge k\}\). More generally, it applies to
an upward-closed family of recovered sets with nondecreasing recovery
curves \(s_i\), under the full-count conditional-independence assumption
of Proposition~\ref{thm:poissonized-identity}.
\end{corollary}
\begin{proof}
Use independent \(U_i\sim\mathrm{Unif}[0,1]\) for the reconstruction
randomness. For each fixed \(u\),
\[
 c\longmapsto\1\{\{i:u_i\le s_i(c_i)\}\text{ is recoverable}\}
\]
is increasing. For each fixed \(u\), the preceding prefix argument
therefore gives the two sandwich inequalities for the corresponding
deterministic count event, with error terms independent of \(u\).
Averaging those inequalities over the auxiliary uniforms \(U_i\)
gives the stated unconditional randomized-recovery bounds.
\end{proof}

\begin{remark}[Scope of transfer]
The inequalities hold for each fixed sampling law, not as an exact
optimizer classification for multinomial counts. First-copy
optimization is known~\cite[arXiv v1, Theorems~2--3]{Anceaume2015}; higher-threshold fixed-read success probabilities require a separate argument. The mean recovered count admits the exact classification below. Nor do arbitrary
upward-closed recovery rules inherit the active-uniform theorem merely
because their probabilities can be computed under independent recovery.
If extra reads can reduce a recovery probability, the monotone-prefix
argument does not apply.
\end{remark}

\subsection{Exact mean at a fixed read count}

\begin{theorem}[Fixed-read expected coverage]\label{thm:fixed-cloud}
Let \(m\ge0,t\ge1,n\ge1\) be integers, with counts from \(m\)
independent draws of law \(p\in\Delta_n\). Write \(H_{m,t}(p)\) for the
expected number of types with at least \(t\) copies. Then
\[
 \max_p H_{m,t}(p)=\max_{1\le q\le n}q\,\Pbb(\Bin(m,1/q)\ge t).
\]
If \(m<t\), all laws tie at zero. For \(t=1,m=1\) all laws tie at one,
and for \(t=1,m\ge2\) the unique optimum is full uniformity.
For \(t\ge2\) and \(t\le m<2t\), the maximum is one and the optimizers
are exactly the laws with support size \(q\) satisfying \(q(t-1)<m\).
In particular, at \(m=2t-1\) every law on at most two types is optimal.
For \(t\ge2,m\ge2t\), every maximizer is uniform on a support attaining
the displayed finite maximum.
\end{theorem}
\begin{proof}
Linearity of expectation gives \(H_{m,t}(p)=\sum_i f(p_i)\) for
\(f(x)=\Pbb(\Bin(m,x)\ge t)\). For \(t=1\) use
\(f(x)=1-(1-x)^m\), strictly concave for \(m\ge2\).
For \(t\le m<2t\) at most one type reaches threshold. Some type does
so with certainty precisely when the support cannot accommodate all
\(m\) draws in cells of capacity \(t-1\). Every feasible count vector
on the support has positive probability, proving the stated equivalence.

Now suppose \(t\ge2,m\ge2t\). Differentiating the binomial tail gives
\(f'(x)=t\binom mt x^a(1-x)^b\), with \(a=t-1\) and \(b=m-t>a\).
Fix two positive coordinates \(x,y=S-x\), \(0<x<S/2\le1/2\).
The sign of the derivative of \(f(x)+f(S-x)\) is the sign of
\(G(x)=\log[f'(x)/f'(y)]\). For \(S<1\) we have
\[
 G'(x)=\frac{aS}{xy}-\frac{b(2-S)}{(1-x)(1-y)} .
\]
Its sign is that of \(aS(1-S)+[aS-b(2-S)]xy\), since
\((1-x)(1-y)=1-S+xy\). This expression starts positive and decreases
strictly as \(x\) increases to \(S/2\). Thus \(G\) first increases
and can then only decrease. Since \(G(0+)=-\infty\) and \(G(S/2)=0\),
an interior sign change can only be from negative to positive.
The two-coordinate sum therefore has no maximum at unequal positive
coordinates. If \(S=1\), then \(G(x)=(a-b)\log(x/y)>0\) for \(x<y\),
with the same conclusion. A maximizer exists by compactness. Applying
this argument to every pair shows that its positive coordinates are equal.
Evaluation gives the formula, also valid in the earlier cases by
their explicit optimizers.
\end{proof}

\section{Bias, random environments, and calibration}
\label{sec:random-environments}
\begin{theorem}[Uniform benchmark and perturbative bias penalty]\label{thm:uniform-penalty}
Work in the Poissonized fixed-\(p\) model with hard threshold \(t=1\).  Then, for every probability vector \(p=(p_1,\ldots,p_n)\) and every \(M>0\),
\[
  \Lambda_1(M;p)=\sum_{i=1}^n e^{-Mp_i}
  \ge n e^{-M/n}.
\]
Equality holds if and only if \(p_i=1/n\) for every \(i\).

Moreover, suppose
\[
  p_i=\frac{1+\varepsilon_i}{n},
  \qquad \sum_{i=1}^n\varepsilon_i=0,
  \qquad \varepsilon_i\ge-1.
\]
Thus the expansion includes boundary sampling laws with \(p_i=0\).
Let
\[
  \alpha=\frac{M}{n},\qquad
  \sigma_2=\frac1n\sum_{i=1}^n\varepsilon_i^2,
\]
\[
  \sigma_3=\frac1n\sum_{i=1}^n|\varepsilon_i|^3,
  \qquad
  \delta_\infty=\max_i|\varepsilon_i|.
\]
Then
\[
  \Lambda_1(M;p)
  =n e^{-\alpha}\left(1+\frac{\alpha^2}{2}\sigma_2+R\right),
\]
where
\[
  |R|\le \frac{\alpha^3}{6}e^{\alpha\delta_\infty}\sigma_3.
\]
\end{theorem}

\begin{proof}
The function \(f(x)=e^{-Mx}\) is strictly convex on \([0,\infty)\).  Jensen's inequality gives
\[
  \frac1n\sum_{i=1}^n e^{-Mp_i}
  \ge e^{-M(\frac1n\sum_i p_i)}=e^{-M/n}.
\]
Thus \(\Lambda_1(M;p)\ge n e^{-M/n}\).  Strict convexity gives equality if and only if all \(p_i\) are equal, hence iff \(p_i=1/n\) for every \(i\).

For the expansion, write \(\alpha=M/n\).  Then
\[
  e^{-Mp_i}=e^{-\alpha}e^{-\alpha\varepsilon_i},
\]
so
\[
  \Lambda_1(M;p)=e^{-\alpha}\sum_{i=1}^n e^{-\alpha\varepsilon_i}.
\]
Taylor's formula gives
\[
  e^{-x}=1-x+\frac{x^2}{2}+\rho(x),
  \qquad |\rho(x)|\le \frac{|x|^3}{6}e^{|x|}.
\]
Taking \(x=\alpha\varepsilon_i\), summing over \(i\), and using \(\sum_i\varepsilon_i=0\), gives
\[
  \sum_i e^{-\alpha\varepsilon_i}
  =n+\frac{\alpha^2}{2}\sum_i\varepsilon_i^2+\sum_i\rho_i,
\]
with
\[
  |\rho_i|\le \frac{\alpha^3}{6}e^{\alpha\delta_\infty}|\varepsilon_i|^3.
\]
After factoring out \(n e^{-\alpha}\), the stated expansion and remainder bound follow.
\end{proof}

\begin{proposition}[Conditional environments and a two-stage guarantee]
\label{thm:random-environment}
Let \(0<\delta,\eta<1\), let \(M\ge0\) be a fixed finite budget,
and let \(P=(P_1,\ldots,P_n)\) be a random probability vector.
Conditional on \(P\), suppose counts are independent Poisson variables of means
\(MP_i\). Put \(q_M(P)=\Pbb(\mathrm{success}\mid P)\).
Then the Poisson-binomial identity and concentration bounds above apply
conditionally, with parameters \(\phi_t(MP_i)\). The unconditional
success probability is \(\E q_M(P)\). If
\[
 \Pbb(q_M(P)\ge1-\delta)\ge1-\eta,
\]
then success probability is at least \((1-\eta)(1-\delta)\).
\end{proposition}
\begin{proof}
Condition on the entire environment, apply the fixed-law identities,
and take expectation. On the displayed good event, the conditional
success probability is at least \(1-\delta\); elsewhere it is
nonnegative.
\end{proof}

\begin{proposition}[Annealed one-read bias penalty]\label{thm:annealed-jensen}
Let \(M>0\) and let \(P=(P_1,\ldots,P_n)\) be a random probability
vector with \(\E P_i=1/n\) for every \(i\). Then
\[
 \E\Lambda_1(M;P)\ge ne^{-M/n},
\]
with equality exactly when \(P_i=1/n\) for every \(i\) almost surely.
Write \(P_i=(1+\varepsilon_i)/n\), \(\alpha=M/n\), and suppose
\(|\varepsilon_i|\le L\) almost surely. Then
\[
 \E\Lambda_1(M;P)
 =ne^{-\alpha}\left[1+\frac{\alpha^2}{2n}\sum_i\E\varepsilon_i^2
                         +R_{\rm ann}\right],
\]
\[
 |R_{\rm ann}|\le\frac{\alpha^3e^{\alpha L}}{6n}
                         \sum_i\E|\varepsilon_i|^3.
\]
\end{proposition}
\begin{proof}
Apply strict Jensen to \(e^{-MP_i}\) coordinatewise and sum.
For the expansion, use \(\sum_i\varepsilon_i=0\) almost surely and
\(e^{-x}=1-x+x^2/2+\rho(x)\),
\(|\rho(x)|\le |x|^3e^{|x|}/6\), then take expectations.
\end{proof}

\begin{theorem}[Conservative calibration guarantee]\label{thm:plugin}
For a fixed true law \(p\in\Delta_n\) and a finite budget \(M\ge0\),
let \(0\le\ell_i\le p_i\).
Let \(\underline q_\ell(M)\) be the probability of at least \(k\)
successes for independent Bernoulli variables with parameters
\(\phi_t(M\ell_i)\). Then the true Poissonized success probability
\(q_p(M)\) satisfies \(q_p(M)\ge\underline q_\ell(M)\).

Let \(0<\delta,\eta<1\). Suppose calibration data produce
nonnegative simultaneous lower bounds \(\widehat\ell_i\) such that
\(\Pbb(\widehat\ell_i\le p_i\text{ for all }i)\ge1-\eta\).
Choose a measurable depth rule
\(M:[0,\infty)^n\to[0,\infty)\). Conditional on calibration,
subsequent counts are independent Poisson variables of means
\(M(\widehat\ell)p_i\), generated using independent fresh randomness.
If the selected finite depth satisfies
\[
 \underline q_{\widehat\ell}\bigl(M(\widehat\ell)\bigr)\ge1-\delta
\]
for every realized calibration vector, then the joint probability of
success over calibration and subsequent sequencing is at least
\((1-\eta)(1-\delta)\).
\end{theorem}
\begin{proof}
Monotonicity of \(\phi_t\) gives
\(\phi_t(M\ell_i)\le\phi_t(Mp_i)\). Coupling the corresponding
Bernoulli indicators by the same independent uniform variables gives
coordinatewise domination and hence the deterministic bound. Conditional
on good calibration, that bound applies at the selected depth; averaging
over calibration gives the two-stage probability guarantee.
\end{proof}

\begin{remark}[Feasibility and decision rules]
A calibration vector with fewer than \(k\) positive lower bounds cannot
yield a positive certified success probability, so feasibility of the
depth-selection rule is a genuine assumption. Lower bounds are not
renormalized, since renormalization could destroy coordinatewise
conservativeness. A theorem valid pointwise in an environment does not
permit a fixed allocation to be replaced silently by an adaptive
allocation depending on the realized environment. In particular,
\(\max_p\E H(p,\mathcal E)\le\E\max_pH(p,\mathcal E)\), and equality
needs an additional argument.
\end{remark}

\section{Further questions and verification scope}
The expected-cloud staircase applies to integer Poisson thresholds and to common real Gamma requirements. The companion
MDS support phases are settled independently in~\cite{LongGamma2026}.
Theorem~\ref{thm:fixed-cloud} gives the exact finite comparison for the fixed-read mean. How its winning support changes with the integer read count remains open here. Further questions concern the fixed-read probability of recovering at least \(k\) types beyond the first feasible budget,
heterogeneous recovery costs, and risk-sensitive objectives such as a
terminal-cloud moment-generating function.
Independent reconstruction given the full counts, and monotonicity
when transferring between read budgets, remain essential hypotheses.

The repository records statement-level dependencies and finite exact
and numerical checks. These support reproducibility and future
formalization but do not replace the analytic proofs; no
proof-assistant certification is claimed. The original comprehensive
source is preserved separately as an archive rather than included as
a third active paper.

\end{document}